\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.07in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Small points on quadratic twists with prescribed large prime factors},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\hh}{\widehat h}
\newcommand{\calU}{\mathcal U}
\newcommand{\calS}{\mathcal S}

\newcommand{\sfq}{\operatorname{sf}}
\newcommand{\sq}{\operatorname{sq}}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the thirty-fourth paper in the series \emph{Complex Geometry of Integers}.}
\title[Small points and prescribed prime factors]{Small points on quadratic twists with prescribed large prime factors}
\begin{document}
\begin{abstract}
Let $E$ be an elliptic curve over the rationals with full rational
two-torsion. For fixed $0<\varepsilon<1$ and each prime
$H^\varepsilon\le q\le cH$, we count positive squarefree $d\le H^4$
with largest prime factor $q$ for which the twist by $d$ has a
nontorsion rational point of canonical height at most
$(\log d)/8+C$. The count has order $H^2/q$, uniformly in $q$,
for suitable constants $c,C$. Apart from a proportion
$O(H^{-1/12}(\log H)^9)$, the nontorsion points in this height range form a
single orbit under sign and translation by rational two-torsion.
In the multiquadratic layer obtained by adjoining $\sqrt q$ to the
field generated by the square roots of smaller primes, the classes
of these points span a space whose dimension equals the twist count
up to the same relative error. The order of magnitude extends to a prescribed product of the prime
factors at least $H^\varepsilon$. The proof puts that product in
the step of an arithmetic progression. We count repetitions on a
quartic surface for small products and on plane cubics for large ones.
\end{abstract}
\maketitle

\section{The count at each prime}
Two arithmetic progressions with common difference $13$ give
\[
 \begin{aligned}
  13\cdot14\cdot27\cdot40&=1365\cdot12^2,\\
  13\cdot 2\cdot15\cdot28&=2730\cdot 2^2.
 \end{aligned}
\]
On $d y^2=x^3-x$ the corresponding points are
$(27/13,12/169)$ for $d=1365$ and $(15/13,2/169)$ for $d=2730$.
Both values of $d$ are squarefree. Their largest prime factor $13$
divides the denominator of $x$, while all prime factors of the
three progression terms are smaller. For the second point,
\[
 \left(\frac{x^2-1}{y},\frac{2x}{y},\frac{x^2+1}{y}\right)
   =(28,195,197)
\]
gives a right triangle of area $28\cdot195/2=2730$.

Both points have infinite order. On the integral model
$Y^2=X^3-d^2X$ with $(X,Y)=(dx,d^2y)$, the doubles have
$X$-coordinates $(449/12)^2$ and $(197/2)^2$, respectively.
Their nonintegrality excludes torsion by the Nagell--Lutz theorem.
Section~\ref{tower} shows that these two points give independent
classes when we adjoin $\sqrt{13}$. We use the separation of prime
factors above to prescribe the large prime factors of a twist while
keeping a point within a constant of the elementary height lower bound.

Fix an elliptic curve $E/\Q$ with full rational two-torsion.
After translating the least root to zero and clearing denominators
by a change of scale, write its twists as
\begin{equation}\label{model}
 E_d:\quad d y^2=f(x)=\prod_{i=1}^3(x-e_i),
 \qquad 0=e_1<e_2<e_3,\qquad e_i\in\Z ,
\end{equation}
with $E=E_1$. Throughout, $d$ is a positive squarefree integer.
We normalize the canonical height by $\hh=\frac12 h_x+O_E(1)$,
where $h_x$ is the logarithmic height of the $x$-coordinate.
For $C>0$ let
\[
 \calS_C(d)=\{P\in E_d(\Q)\text{ of infinite order}:
                  \hh(P)\le\tfrac18\log d+C\}.
\]
Two points $P,P'$ are in the same orbit if $P'=\pm P+T$ for some $T\in E_d[2]$.
This action preserves the height. Write $P^+(d)$ for the largest
prime factor, with $P^+(1)=1$, and put
\[
 N_C(H,q)=\#\{d\le H^4:P^+(d)=q,\ \calS_C(d)\ne\varnothing\}.
\]

\begin{theorem}\label{main}
For each $0<\eps<1$ there are $0<c,\kappa<1$ and $C>0$,
depending only on $E,\eps$, such that for all sufficiently large
$H$ and every prime $H^\eps\le q\le cH$,
\[
 N_C(H,q)\asymp_{E,\eps} H^2/q .
\]
The lower bound holds already for $\kappa H^4\le d\le H^4$.
Among the twists counted by $N_C(H,q)$, at most
\[
 O_{E,\eps}\left(\frac{H^2}{q}H^{-1/12}(\log H)^9\right)
\]
have more than one orbit in $\calS_C(d)$.
\end{theorem}

Thus the scale for $d\le X$ is $\sqrt X/q$ with $H=X^{1/4}$.
The exceptional set concerns points in the indicated height range.
It gives no upper bound for the full Mordell--Weil rank.

More generally define
\[
 L_\eps(d,H)=\prod_{\substack{p\mid d\\p\ge H^\eps}}p .
\]
Here and below $p$ denotes a prime, and empty products equal one.

\begin{theorem}\label{prescribed}
With suitable common constants $c,\kappa,C$ in
Theorem~\ref{main}, let $Q\le cH$ be a positive squarefree integer
whose prime factors are all at least $H^\eps$. Then
\begin{align*}
 \frac{H^2}{Q}
 &\ll_{E,\eps}
 \#\{ \kappa H^4\le d\le H^4:L_\eps(d,H)=Q,\
                                    \calS_C(d)\ne\varnothing\}\\
 &\le \#\{d\le H^4:L_\eps(d,H)=Q,\ \calS_C(d)\ne\varnothing\}
 \ll_{E,\eps} \frac{H^2}{Q}.
\end{align*}
The lower bound holds with every prime divisor of $d/Q$ at most
$H^{\eps/2}$ and a point in $\calS_C(d)$ whose reduced
$x$-denominator is divisible by $Q$.
\end{theorem}

For $Q=q$ the lower bound gives twists with exactly one prime
factor at least $H^\eps$. The upper bound in Theorem~\ref{main}
allows further large prime factors. For a general $Q$ its prime
factors can occur in different linear factors of the associated
quartic. We give the single-orbit estimate only for the count
with one specified largest prime.

\subsection{Relation to earlier results}
Le Boudec \cite{LB} studied the least canonical height of a point of
infinite order on a quadratic twist. The lower bound
$\frac18\log d-O_E(1)$ and the scale $\sqrt X$ for small points in
the unrestricted family are known in this setting
\cite[\S1]{Petit}.
Petit \cite[Theorem~1]{Petit} obtained an asymptotic of order
$\sqrt X(\log X)^\lambda$ with height bound
$(\frac18+\alpha)\log d$ for fixed $0<\alpha<1/120$, where $\lambda$
counts the irreducible factors of the cubic. We use his idea of
counting repeated values on a quartic surface. The height window
here has fixed additive width, and the prime is specified
individually.

Im and Kim \cite{IK} constructed $\theta$-congruent numbers divisible
by prescribed primes. In Theorem~\ref{prescribed} the entire set of
prime factors above a threshold is fixed, and we count distinct
squarefree values subject to a height bound.
Lachand \cite[Theorem~1.1]{Lachand} counts simultaneous smooth values
of systems of affine-linear forms with bounded linear coefficients.
The error $o(H^2)$ for a fixed system need not resolve a count of
order $H^2/Q$. Substituting a multiple of $Q$ for one variable would
also introduce growing coefficients. Our lower bound uses only the
density of smooth integers in a single interval and a finite
progression theorem. To control repetitions for large $Q$ we
exploit the divisibility of two denominators. This gives a second
estimate which overlaps the range of the surface bound.

Section~\ref{tower} describes the resulting independent points in a
multiquadratic extension. Section~\ref{sparse} treats $y^2=x^3-x$
when $q$ grows more slowly than any fixed power of $H$. In that
range we allow a growing additive height error and determine the
exponent of $q$ up to $o(1)$.

\section{Heights and the four linear factors}\label{heights}
Write $x=b/a$ with $a>0$ and $\gcd(a,b)=1$, and set
\[
 F(a,b)=a\prod_{i=1}^3(b-e_i a),\qquad B(a,b)=\max(a,|b|).
\]
For a positive integer $n$, let $\sfq(n)$ be its squarefree part and
$\sq(n)$ the positive integer with $n=\sfq(n)\sq(n)^2$.

\begin{lemma}\label{height}
For any nontorsion point of $E_d(\Q)$ we have
\[
 F(a,b)=du^2,\qquad u\in\Z_{>0},\qquad
 \hh(P)=\tfrac12\log B(a,b)+O_E(1)
             \ge\tfrac18\log d-O_E(1).
\]
If $P\in\calS_C(d)$, then $B(a,b)\ll_{E,C}d^{1/4}$ and
$u\ll_{E,C}1$. Conversely, any positive value $F(a,b)=du^2$
gives a point $(b/a,u/a^2)$, even before reducing $b/a$.
\end{lemma}
\begin{proof}
Clearing denominators gives $F=d(a^2 y)^2$. A reduced denominator
of $a^2 y$ would have its square dividing the squarefree integer $d$.
The isomorphism $(x,y)\mapsto(x,\sqrt d\,y)$ to the fixed curve
preserves the canonical height and the $x$-coordinate. The usual
height comparison on that curve gives the stated uniformity
\cite[Lemma~3]{LB}. Now $d\le F\ll_E B^4$ proves the lower
bound, and $B\ll_{E,C}d^{1/4}$ bounds $u$. Substitution gives the
converse. The same height comparison applies to torsion points.
In particular a point with $F>0$ and sufficiently large squarefree
part must have infinite order, since reduction of $b/a$ divides
$F$ by a fourth power.
\end{proof}

For the upper bound in Theorem~\ref{prescribed}, assign each $p\mid Q$
to a linear factor of $F$ divisible by $p$. The number of assignments
is at most $4^{1/\eps}$. Each gives $Q$ pairs of residue classes
modulo $Q$, by the Chinese remainder theorem. The box $B\ll_{E,C}H$
therefore contains $O_{E,C,\eps}(Q(H/Q+1)^2)=O_{E,C,\eps}(H^2/Q)$
possible pairs. Each pair determines $d$. For Theorem~\ref{main}
use just the condition $q\mid F$.

If $q$ is larger than all the root differences and $q\mid d$, one
can arrange $q\mid a$ by a translation in $E_d[2]$. Indeed, if
$q\nmid a$ then $q\mid b-e_i a$ for one $i$, and translation by
$(e_i,0)$ acts on the $x$-coordinate by
\begin{equation}\label{trans}
 x\longmapsto e_i+\frac{(e_i-e_j)(e_i-e_k)}{x-e_i},
 \qquad \{i,j,k\}=\{1,2,3\}.
\end{equation}
This follows from the chord through the two points on $E$.
The new denominator is divisible by $q$ even after reduction.

\section{Counting repeated squarefree parts}\label{repeat}
For a positive integer $Q\le H$ let $R_C(H,Q)$ count ordered pairs
$(P,P')$ on the same $E_d$, summed over $d\le H^4$, such that both
points lie in $\calS_C(d)$, belong to different orbits, and have
reduced $x$-denominators divisible by $Q$. We count the points
with both signs separately.

\begin{proposition}\label{pairs}
Uniformly for $1\le Q\le H$ and fixed $C>0$,
\[
 R_C(H,Q)\ll_{E,C}\frac{H^2}{Q}\,H^{-1/12}(\log H)^9
 \qquad (H\ge 3).
\]
\end{proposition}
By \eqref{trans}, each twist contributing to the exceptional set in
Theorem~\ref{main} contributes to $R_C(H,q)$ after translating the two
points separately. No smoothness condition is needed in the proposition.

\subsection{A surface bound}
Write the reduced fractions as $b/a,b'/a'$. By Lemma~\ref{height}
we have $B(a,b),B(a',b')\ll H$, and for some bounded positive
integers $u,v$,
\begin{equation}\label{surf}
 v^2 F(a,b)=u^2 F(a',b')\ne0 .
\end{equation}
We fix $u,v$ throughout the argument. Each rational projective
point in these four coordinates gives at most one pair of reduced
fractions and at most four choices of signs for the two ordinates.
The projective quartic in \eqref{surf}, allowing zero values, is
smooth. Indeed the two partial derivatives of a binary form with
distinct linear factors can vanish simultaneously only at the origin,
by Euler's identity and simplicity of the roots.

We record the contribution of lines explicitly. A line meeting the
locus $F\ne0$ projects with rank two onto each coordinate pair.
If one projection had rank one, its binary form on the two line
parameters would be a nonzero multiple of a fourth power. The other
projection would also have rank one, with the same linear factor.
The two parameters would then describe only a point. Thus every such
line is the graph of an invertible matrix $A$ sending $(a,b)$ to
$(a',b')$ and satisfying
\[
 F\circ A=(v/u)^2 F .
\]
There are finitely many such matrices, since the projective
transformation permutes four distinct roots and its scalar has at most
four choices. A line with at least two rational points is rational,
so $A$ then has rational entries.

The induced transformation on $x$ sends infinity to a root of $F$
on $\PP^1$, possibly infinity itself. If it sends infinity to $e_i$,
compose it with \eqref{trans}. In homogeneous coordinates the latter
has matrix
\[
 (a,b)\longmapsto(b-e_i a,\ e_i(b-e_i a)+D_i a),
 \qquad D_i=(e_i-e_j)(e_i-e_k).
\]
Substitution multiplies $F$ by $D_i^2$. We now have a rational
transformation fixing infinity and scaling $F$ by a positive
constant. It has the form $x\mapsto r x+s$ with $r^3>0$ by
comparison of leading terms after dividing by the fourth power of
the denominator multiplier. It permutes the three ordered real roots,
so it is the identity. Thus the original line pairs points in the
same orbit. The remaining lines meeting $F\ne0$ account for $O_E(1)$
rational points for each $u,v$.

Salberger's bound for a smooth quartic surface outside the lines
\cite[Corollary~6.4]{Sal} now gives
\begin{equation}\label{surfacebound}
 R_C(H,Q)\ll_{E,C} H^{3/2}(\log H)^4 .
\end{equation}

\subsection{A bound with fixed denominators}
For fixed $a,a'$ divisible by $Q$, \eqref{surf} defines a cubic in
$b,b'$. In the coordinates $x=b/a,\ x'=b'/a'$ it is
\begin{equation}\label{slice}
 f(x')=\mu f(x),\qquad \mu=\frac{v^2 a^4}{u^2 a'^4}>0 .
\end{equation}
If the cubic is reducible over $\mathbb C$, it has a line component.
Neither variable can be constant on such a line. The resulting
affine map $x'=r x+s$ permutes the three roots. Taking differences
of two images shows that $r$ is real, and $r^3=\mu>0$. Again the
map is the identity. Thus for $\mu\ne1$ the cubic is absolutely
irreducible.

For $\mu=1$ the diagonal contributes no pairs from different orbits.
Translate the variables by the mean of the roots, so that the cubic
polynomial becomes $z^3+A z+B_0$. Its three distinct real roots
give $A<0$. The remaining factor in \eqref{slice} defines the
smooth conic
\[
 z^2+zz'+z'^2=-A .
\]
The condition $\mu=1$ is $va^2=ua'^2$. It permits unequal
denominators but fixes their ratio, so it occurs for $O_{E,C}(H/Q)$
pairs of denominators.

For an absolutely irreducible plane curve of degree $k\ge2$,
Pila's theorem \cite{Pila} bounds the number of integral points
in a square of side $O(H)$ by $O_k(H^{1/k}(\log H)^{2k+3})$,
uniformly in the coefficients for a fixed box constant. Apply this
in the original variables $b,b'$, since invertible affine changes
preserve absolute irreducibility. Summing over the denominators gives
\begin{equation}\label{planebound}
 R_C(H,Q)\ll_{E,C}
   (H/Q)^2 H^{1/3}(\log H)^9
   +(H/Q) H^{1/2}(\log H)^7 .
\end{equation}
Use \eqref{surfacebound} for $Q\le H^{5/12}$ and
\eqref{planebound} for $Q>H^{5/12}$. Dividing by $H^2/Q$ gives
Proposition~\ref{pairs}.

\section{Prescribing the large prime factors}\label{construct}
Call a positive integer $y$-smooth if its prime factors are at most
$y$. For fixed $0<\eps<1$ there exist $\eta>0$ and $Z_0\ge2$ such
that for every real $Z\ge Z_0$ at least $\eta Z$ integers in
$[Z/2,Z]$ are $Z^{\eps/2}$-smooth. Indeed the Dickman asymptotic
\cite{Hil} for fixed parameter $2/\eps$ gives their number as
$(\tfrac12\rho(2/\eps)+o(1))Z$, where $\rho$ is positive at every
fixed positive argument. Here the same smoothness bound is used at
both ends of the interval.

\begin{lemma}\label{window}
There is an integer $M$ depending only on $E,\eps$ with the following
property. For all sufficiently large $H$, uniformly in positive
integers $Q$ with $Y=H/(4MQ)\ge Z_0$, there are
$\gg_{E,\eps}HY$ triples $(h,j,b)$ with
\[
 Y/2\le h\le Y,\qquad 1\le j<M,\qquad a=jQh,\qquad
 H/2\le b-e_i a\le H\quad (1\le i\le3),
\]
such that $h$ and all three $b-e_i a$ are $H^{\eps/2}$-smooth.
\end{lemma}
\begin{proof}
Let $\calU$ be the $H^{\eps/2}$-smooth integers in $[H/2,H]$.
Choose $M$ by Szemer\'edi's theorem \cite{Sz} so that any subset
of $\{0,\ldots,M-1\}$ of size at least $\eta M/2$ contains a
progression of length $e_3+1$ with positive step.
There are at least $\eta Y$ choices of $Y^{\eps/2}$-smooth $h$
in $[Y/2,Y]$. Fix one such $h$. For each integer $1\le t\le H$
mark the indices $i$ for which
\[
                  t+iQh\in\calU,\qquad 0\le i<M.
\]
Every element of $\calU$ is counted $M$ times, since $MQh\le H/4$.
There are at least $\eta HM$ marks. At least $\eta H/2$ of the
windows therefore contain at least $\eta M/2$ marks. In each such
window choose a progression of marked indices
$i_0,i_0+j,\ldots,i_0+e_3 j$. With
\[
          b=t+(i_0+e_3j)Qh,\qquad a=jQh ,
\]
the indices $i_0+(e_3-e_i)j$ supply exactly the three required
values. For fixed $h,j,b$ the final index admits at most $M$
choices, each determining $t$. This proves the bound.
\end{proof}

\begin{lemma}\label{square}
Let $M$ be as in Lemma~\ref{window}. For all sufficiently large $H$,
uniformly in positive squarefree integers $Q$ with $Y=H/(4MQ)\ge Z_0$
and every prime divisor of $Q$ at least $H^\eps$,
$\gg_{E,\eps}HY$ triples of Lemma~\ref{window} satisfy
\[
 \gcd(a,b)\ll_{E,\eps}1,\qquad \sq(F(a,b))\ll_{E,\eps}1 .
\]
For each of them $Q$ divides the reduced denominator of $b/a$.
\end{lemma}
\begin{proof}
Write $w_i=b-e_i a$. The integer $Q$ is coprime to $jh\prod_i w_i$
for large $H$. We first discard triples for which one of
$h,w_1,w_2,w_3$ is divisible by $l^2$ for an integer $l>T$.
For fixed $j,l$, the number lost from $h$ is at most
$(Y/l^2)H$. For $w_i$ fix $h$ and count positive multiples of $l^2$
up to $H$, each giving one $b$. The same bound applies.
Discard also $\gcd(h,b)>T$. For fixed $j$ this costs at most
$\sum_{l>T}(Y/l)(H/l)$. The total cost is $O(MHY/T)$.
Choose $T$ sufficiently large after $M$ so that a fixed positive
fraction of the triples remains.

Now $\gcd(a,b)\le MT$, and $\gcd(w_i,w_k)$ divides
$|e_i-e_k|\gcd(a,b)$ for $i\ne k$. Also $\gcd(h,w_i)=\gcd(h,b)$.
For positive integers $n_1,\ldots,n_s$,
\[
 \sq\Big(\prod_i n_i\Big)
 \ \bigm|\ \prod_i\sq(n_i)\prod_{i<k}\gcd(n_i,n_k).
\]
Indeed at a prime occurring to odd exponent in $r$ of the factors,
the extra exponent required on the right is $\lfloor r/2\rfloor$,
at most $\binom r2$. Apply this to $j,h,w_1,w_2,w_3$.
The squarefree factor $Q$ contributes nothing to the square part
and survives reduction of the fraction since $\gcd(Q,b)=1$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{prescribed} and~\ref{main}]
Take $c\le(4MZ_0)^{-1}$. In the retained triples,
\[
 \frac{H}{8M}\le a\le\frac H4,\qquad
 \frac{H^4}{64M}\le F(a,b)\le\frac{H^4}{4}.
\]
Hence $d=\sfq(F(a,b))$ lies in $[\kappa H^4,H^4]$ for a fixed
$\kappa>0$. The primes of $Q$ occur exactly once in $F$, and the
remaining factors are $H^{\eps/2}$-smooth. Lemma~\ref{height} puts
the resulting points in $\calS_C(d)$ for a common $C$, since
$B(a,b)\le H$ and $d\ge\kappa H^4$.

A reduced fraction specifies the original pair up to a bounded
common factor. For fixed $a$ there are at most $M$ choices of
$j$ and then $h$ is fixed. We thus have $\gg H^2/Q$ distinct
fractions. Choose a sign for each point and retain one such point
per orbit, losing a factor of at most eight. All retained
denominators are divisible by $Q$. If $k$ retained points give the
same $d$, they contribute $k(k-1)$ ordered pairs to $R_C(H,Q)$.
The loss from counting this $d$ only once is at most that number.
Proposition~\ref{pairs} bounds the total loss by $o(H^2/Q)$ uniformly.

This proves the lower bound for prescribed $Q$, hence also for
$P^+(d)=q$ by taking $Q=q$. The upper bounds were proved in
Section~\ref{heights}, and the exceptional count follows from
\eqref{trans} and Proposition~\ref{pairs}.
\end{proof}

\section{The contribution to a multiquadratic extension}\label{tower}
For a prime $q$ put
\[
 K_{\le q}=\Q(\sqrt p:p\le q),\qquad
 K_{<q}=\Q(\sqrt p:p<q).
\]
Inside $(E(K_{\le q})/E(K_{<q}))\otimes_{\Z}\Q$ let $V_C(H,q)$
be spanned by the classes of $(x,\sqrt d\,y)$ with
$(x,y)\in\calS_C(d)$, $d\le H^4$ and $P^+(d)=q$.

\begin{corollary}\label{towercor}
For fixed $C>0$ and every prime $\max_{i,j}|e_i-e_j|<q\le H$,
\begin{equation}\label{excess}
 0\le \dim_{\Q} V_C(H,q)-N_C(H,q)\le \tfrac18 R_C(H,q).
\end{equation}
In the range and with the constants of Theorem~\ref{main}, uniformly
in $q$ as $H\to\infty$,
\[
 \frac{\dim_{\Q} V_C(H,q)}{N_C(H,q)}
 =1+O_{E,\eps}\bigl(H^{-1/12}(\log H)^9\bigr).
\]
In particular $\dim_{\Q} V_C(H,q)\asymp_{E,\eps}H^2/q$.
\end{corollary}
\begin{proof}
For each $d$ counted by $N_C(H,q)$ let $r_d$ be the number of orbits
in $\calS_C(d)$ and let $V_d$ be the span of the corresponding classes.
The automorphism changing only the sign of $\sqrt q$ negates each
lift $P=(x,\sqrt d\,y)$ and fixes $E(K_{<q})$ pointwise.
If the class of $P$ vanished after tensoring with $\Q$, some positive
multiple $nP$ would lie in $E(K_{<q})$. This would give $2nP=0$,
contrary to the infinite order of $P$.

The full group $\operatorname{Gal}(K_{\le q}/\Q)$ acts on $V_d$
through the character $\sigma\mapsto\sigma(\sqrt d)/\sqrt d$.
Distinct squarefree $d$ give distinct characters, so the sum of
the $V_d$ is direct. Translation by two-torsion disappears after
tensoring, and negation preserves the line spanned by a class.
Hence $1\le\dim_{\Q}V_d\le r_d$ and
\[
 0\le\dim_{\Q}V_C(H,q)-N_C(H,q)\le\sum_d(r_d-1).
\]

By \eqref{trans} each orbit has a representative whose reduced
$x$-denominator is divisible by $q$. Its negative is a distinct
representative with the same denominator. Each ordered pair of
different orbits thus contributes at least four ordered pairs of
points to $R_C(H,q)$. Consequently
\[
 R_C(H,q)\ge 4\sum_d r_d(r_d-1)\ge 8\sum_d(r_d-1).
\]
This proves \eqref{excess}. Proposition~\ref{pairs} and the lower
bound in Theorem~\ref{main} give the relative error upon division
by $N_C(H,q)$.
\end{proof}

For the two points in Section~1, changing the sign of $\sqrt{13}$
alone negates both lifts. Changing the sign of $\sqrt2$ alone fixes
the lift for $1365$ and negates the lift for $2730=2\cdot1365$.
Their classes are therefore independent in the rationalized quotient
at $q=13$. The asymptotic formula concerns only the subspace generated
by the points satisfying the height and twist bounds.

\section{A smaller largest prime for the congruent number curve}\label{sparse}
In this section we use the unshifted model $d y^2=x^3-x$.
The height comparison and the four-congruence upper bound of
Section~\ref{heights} apply with roots $-1,0,1$. We allow the
density of the set used to form progressions to tend to zero.
All logarithms are natural.

\begin{theorem}\label{thin}
Let $q$ tend to infinity through primes and let $m=m(q)$ be integers
tending to infinity with
\[
 m\log\log q=o((\log q)^{1/9}).
\]
Put $H=q^m$ and $W=(m\log\log q)^9$. There exists an absolute
constant $D>0$ such that
\[
 \#\{d\le H^4:P^+(d)=q,\ \calS_{DW}(d)\ne\varnothing\}
                =q^{2m-1+o(1)} .
\]
The lower bound $q^{2m-1-o(1)}$ holds with $d\ge H^4\exp(-DW)$.
For any fixed finite set of rational primes, this many twists may
be chosen in a common local square class at each of those primes.
The classes may depend on $q$.
\end{theorem}

\begin{proof}
Choose a fixed modulus $L$ divisible by eight and by the specified
odd primes. Restrict all auxiliary primes below to $1\bmod L$.
Let $M=\lceil\exp(KW)\rceil$ for a sufficiently large absolute
constant $K$. In particular $M=q^{o(1)}$. Use three disjoint intervals
of primes,
\[
 (q/2,q),\qquad(q/4,q/3),\qquad(q/(64M),q/(32M)).
\]
Let $\calU$ consist of products of $m$ distinct primes from the first
interval. Take $h$ to be any product of $m-2$ distinct primes from
the second and $r$ any prime from the third. The prime number theorem
in fixed progressions and the bound $\binom nk\ge(n/k)^k$ give,
with $\delta=|\calU|/H$,
\begin{align}
 \delta&\ge (c_L/(m\log q))^m,\qquad
 \log(1/\delta)\le 3m\log\log q,\label{dense}\\
 \#\{h\}&\ge(c_Lq/(m\log q))^{m-2},\qquad
 \#\{r\}\gg_L q/(M\log q).\notag
\end{align}
The second inequality in \eqref{dense} holds eventually for each
fixed $L$.

For each $(h,r)$ mark $\calU$ in the windows $t+i qhr$,
$1\le t\le H$ and $0\le i<M$. Every element is counted $M$ times
because
\[
 Mqhr\le \frac{H}{32\cdot3^{m-2}}< (q/2)^m .
\]
At least $\delta H/2$ windows have at least $\delta M/2$ marks.
By Bloom and Sisask \cite[Theorem~1]{BS}, a subset of $M$
consecutive integers with no nonconstant three-term progression has
size at most $M\exp(-c_0(\log M)^{1/9})$ for an absolute $c_0>0$.
Take $c_0K^{1/9}>4$. By \eqref{dense} each of the indicated windows
gives three terms
\[
 b-a,\ b,\ b+a\in\calU,\qquad a=j qhr,\qquad 1\le j<M .
\]
For fixed $h,r$ each triple occurs in at most $M$ windows.

All primes of these three terms exceed $q/2$, and none divides $2a$.
The terms are therefore pairwise coprime and coprime to $a$.
Also $r>M$ eventually. Consequently
\[
 d=qhr\,\sfq(j)(b-a)b(b+a),\qquad
 \frac{H^4}{64M\,4^{m-2}2^{3m}}<d\le H^4.
\]
The formula gives $P^+(d)=q$ and a point with $x=b/a$.
Lemma~\ref{height} gives infinite order for large $q$ and
$\hh\le\frac18\log d+O(\log M+m+1)$. These estimates permit a
common absolute $D$.

The second and third intervals recover $h,r$ from $d$. The $3m$
primes in the first interval can be assigned to the ordered terms
in at most $3^{3m}$ ways. Each assignment determines $a,b,j$.
After retaining a most frequent $j$ we thus obtain at least
\[
 \frac{\#\{h\}\,\#\{r\}\,|\calU|}{2M^2\,3^{3m}}
                  \ge q^{2m-1-o(1)}
\]
distinct twists. All the auxiliary primes are local squares at the
specified primes, so $d$ has the class of $q\sfq(j)$ at each of them.

Conversely the height bound gives $B\ll H\exp(2DW)=Hq^{o(1)}$
by the fixed-curve comparison. Counting the four lines modulo $q$
as in Section~\ref{heights} yields at most $q^{2m-1+o(1)}$ twists.
\end{proof}

\subsection*{An arithmetic example}
For an instance of the factor assignment take $q=7207$, $m=2$,
$M=13$, $h=1$, $r=17$ and $j=6$, omitting the local congruence restrictions.
The progression with centre $b=18268127$ and step $a=735114$ is
\[
 3911\cdot4483,\qquad 3863\cdot4729,\qquad 4051\cdot4691 .
\]
Its indices in the window starting at $b-a$ are $0,6,12$.
The six primes exceed $q/2$ and are smaller than $q$.
Here $F(a,b)=a(b-a)b(b+a)$ is already squarefree.
The example checks the factorization argument independently of the
density threshold for $M$.

Corollary~\ref{towercor} already gives a rank increase at $q$ exceeding
any fixed power of $q$ by taking $H=q^m$ and $\eps=1/m$ for an
arbitrarily large fixed integer $m$. Theorem~\ref{thin} allows $m$ to
grow in an explicit range and gives $q^{2m-1-o(1)}$ independent points
by the same character argument. Its additive height allowance grows
with $q$. The exceptional-set estimate in Theorem~\ref{main} concerns
the fixed-width range only.

\subsection*{Computational supplement}
Run \texttt{python3 anc/check.py} with Python 3.10 or later and
assertions enabled. The program uses the standard library and exact
arithmetic. It checks the two opening examples, the doubles, the
triangle areas, the character values in Section~\ref{tower},
denominator reduction, the progression construction and examples
of the slice classification. The recorded output is in
\texttt{anc/check.txt}. The proofs use no numerical estimate from
these tests.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on quadratic twists and multiquadratic extensions in the series Complex Geometry of Integers. He approved the addition of the triangle of area 2730 and the quantitative comparison between the dimension of the small-point span and the twist count.

OpenAI's ChatGPT and Codex contributed to the development of the results, the proofs, the examples, the verification program and the English manuscript. AI tools generated most of the text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{BS}
T.~F.~Bloom and O.~Sisask,
An improvement to the Kelley--Meka bounds on three-term arithmetic progressions,
\href{https://arxiv.org/abs/2309.02353}{arXiv:2309.02353}.
\bibitem{Hil}
A.~Hildebrand,
On the number of positive integers $\le x$ and free of prime factors $>y$,
\href{https://doi.org/10.1016/0022-314X(86)90013-2}{\emph{J. Number Theory}
\textbf{22} (1986), 289--303}.
\bibitem{IK}
B.-H.~Im and H.~Kim,
A parametrization of $\theta$-congruent numbers with many prime factors
and with prescribed prime factors,
\href{https://doi.org/10.1016/j.jmaa.2018.01.068}{\emph{J. Math. Anal. Appl.}
\textbf{462} (2018), 407--427}.
\bibitem{Lachand}
A.~Lachand,
On the representation of friable integers by linear forms,
\href{https://doi.org/10.4064/aa8153-9-2017}{\emph{Acta Arith.}
\textbf{181} (2017), 97--109}.
\bibitem{LB}
P.~Le Boudec,
Height of rational points on quadratic twists of a given elliptic curve,
\href{https://doi.org/10.1112/blms/bdv068}{\emph{Bull. Lond. Math. Soc.}
\textbf{48} (2016), 99--108}.
\bibitem{Petit}
J.~Petit,
On the number of quadratic twists with a rational point of almost minimal height,
\href{https://doi.org/10.1093/imrn/rnaa326}{\emph{Int. Math. Res. Not.}
\textbf{2022} (2022), 7056--7099}.
\bibitem{Pila}
J.~Pila, Density of integer points on plane algebraic curves,
\href{https://doi.org/10.1155/S1073792896000554}{\emph{Int. Math. Res. Not.}
\textbf{1996} (1996), 903--912}.
\bibitem{Sal}
P.~Salberger, Counting rational points on projective varieties,
\href{https://doi.org/10.1112/plms.12508}{\emph{Proc. Lond. Math. Soc.}
\textbf{126} (2023), 1092--1133}.
\bibitem{Sz}
E.~Szemer\'edi,
On sets of integers containing no $k$ elements in arithmetic progression,
\href{https://doi.org/10.4064/aa-27-1-199-245}{\emph{Acta Arith.}
\textbf{27} (1975), 199--245}.
\end{thebibliography}
\end{document}